\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,top=0.94in,bottom=0.96in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quasi-Polylogarithmic Multi-Server PIR at the Cost of Two},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\aaA}{\mathcal A}
\newcommand{\calM}{\mathcal M}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Quasi-Polylogarithmic Multi-Server PIR\\[2pt]
at the Cost of Two}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Ragavan gave a two-server protocol for private information retrieval
(PIR) that communicates $2^{O((\log\log N)^2)}$ bits to retrieve one
bit of an $N$-bit database. Ball, Podolskii and Prior obtained the
same bound in concurrent work. We extend Ragavan's method to match
the two-server communication bound for every fixed number of servers,
even when all but one collude.

For $t+1$ servers with privacy against any $t$, the power of
$\log\log N$ in the exponent of Ragavan's communication bound is
$1+\ceil{\log_2(t+1)}$. We reduce this power to two for every fixed
$t\ge2$.

Our protocol takes one round, requires no database preprocessing and
has perfect privacy and correctness. For every fixed $t\ge1$ and
$\eps>0$, total communication and client time are
$2^{O_{t,\eps}((\log\log N)^2)}$, and each server answers in
$O_{t,\eps}(N^{1+\eps})$ time. For two servers we give a single
protocol with $N^{1+o(1)}$ server time.

We also construct binary distributed point functions for $2t+1$
parties with perfect privacy against any $t$. Keys have
$2^{O_{t,\eps}((\log\log N)^2)}$ bits, and evaluating a key at one
point takes $O_{t,\eps}(N^\eps)$ time. For a fixed family of allowed
coalitions, we achieve these bounds with XOR reconstruction exactly
when no two coalitions cover all parties.

We add servers one at a time. At each step we express a product of
query bits held by two servers as a sum of local answers weighted by
coefficients known to the client. We control the degrees of both
servers' answers so that we can repeat the step. To reduce server
time, we first run the protocol on short blocks of the address and
expand only those factors that survive several steps of degree
reduction.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}\label{sec:ai}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
AI models developed the constructions and proofs in this paper and
wrote most of the text. The author chose the research questions,
directed the work and takes responsibility for the paper.

\pa{Research}
The author asked whether Ragavan's PIR construction and the
three-party distributed point functions of Bunn et al.~\cite{BKKO}
and Zyskind, Yanai and Pentland~\cite{ZYP} shared an idea that
could lead to more efficient protocols. The overlapping pairs in
those constructions suggested how to distribute a PIR query among
several parties. The author chose to pursue two questions together.
Can PIR match the two-server communication bound when all but one
server collude? What key lengths and evaluation times would this
give for distributed point functions with an honest majority?

\pa{Models}
OpenAI's ChatGPT and Codex developed the method for adding a server,
the degree bounds that allow the method to be iterated, and the
algorithm that delays the expansion of block answers. They also
developed the reduction to distributed point functions and the
argument for general families of coalitions. Anthropic's Claude
Fable~5.2 reviewed the proofs independently.

\pa{Checking}
Two separate sessions of Claude Fable~5.2 each began with a draft
of the paper and no previous review. Both took Ragavan's row
polynomial theorem as given. The first reviewer also wrote programs
to test small instances of the polynomial identities, the distribution
of the queries and the two-server construction. The second reviewer
checked a revised draft and then examined the changes to the proofs
in subsequent versions. These included a more precise description
of the random bits needed to simulate a coalition's view and an
explicit choice of parameters for the server time bound. ChatGPT
and Codex also wrote programs that enumerated the views of small
coalitions and checked the parameter choices in the running time
analysis.

\pa{Writing}
ChatGPT and Codex drafted the manuscript and revised it in response
to the author's directions and the mathematical reviews. The author
chose to lead with the comparison to two-server PIR and to present
the application to distributed point functions in the same paper.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Three servers hold copies of the same $N$-bit database. A client
wants to read one bit while hiding its location from any two of the
servers. Must the client communicate more than in two-server private
information retrieval (PIR)~\cite{CGKS}, where the index must remain
hidden from either server alone?

The two-server problem gives a benchmark. In any PIR protocol for
$t+1$ servers with privacy against $t$, one machine can simulate the
first $t$ servers and another can simulate the last. Neither machine
learns the index. This gives a two-server protocol with exactly the
same total communication.

We match the best known two-server communication bound for every
fixed $t$. Ragavan~\cite{R} and Ball, Podolskii and Prior~\cite{BPP}
obtained $2^{O((\log\log N)^2)}$ bits for two servers. Ragavan's
extension to three servers with privacy against two used
$2^{O((\log\log N)^3)}$ bits. Our protocol keeps the power of
$\log\log N$ at two for every fixed number of servers. The constant
in the exponent may depend on $t$.

To see the difficulty, return to three servers. The client can
send three uniformly random words conditioned on their XOR being
the desired index $\alpha$. Any two words are independent of
$\alpha$. But expanding the test $[y=\alpha]$ for a public position
$y$ produces terms involving bits of all three words. No server can
evaluate such a term alone. We extend the queries so that each term
splits into a sum of functions of a single server's query, with
coefficients known to the client.

\subsection{Results}

Write $[N]=\{0,\ldots,N-1\}$, $w=\ceil{\log N}$ and
$J=\ceil{\log(w+2)}$, where $N\ge2$ and logarithms are binary.
The client sends one query to each server and uses the replies to
recover $f_\alpha$ from the replicated database $f\in\F^N$.
A server's \emph{unit answer} at $y$ is its reply on the unit vector
$e_y$. For linear answers this is the contribution of a set bit at $y$.

\begin{theorem}[PIR]\label{thm:pir}
Fix $p\ge2$ and $\eps>0$. There is a one-round $p$-server PIR protocol
with perfect correctness and perfect privacy against any $p-1$ servers.
Total communication and client time are $2^{O_{p,\eps}(J^2)}$.
Each server computes a unit answer in $O_{p,\eps}(N^\eps)$ time and
answers a database in $O_{p,\eps}(N^{1+\eps})$ time. Over $\F$, each
answer is linear in the database for a fixed query, and decoding is
linear in the answers for a fixed target and client coins.
\end{theorem}

The PIR client retains its decoding coefficients. In a distributed
point function (DPF)~\cite{GI}, the client disappears after distributing
keys. We give copies of each query to several parties and share its
decoding coefficients among them. The holder sets have to intersect
in a way that leaves at least one share of each coefficient hidden.

\begin{theorem}[Honest-majority DPFs]\label{thm:dpf}
Fix $t\ge1$ and $\eps>0$. There is a $(2t+1)$-party DPF for
$y\mapsto\beta[y=\alpha]$, with $\beta\in\F$, in which the XOR of the
outputs is always correct. Any $t$ keys jointly hide $(\alpha,\beta)$
perfectly. Key length and generation time are $2^{O_{t,\eps}(J^2)}$.
Evaluating one key at one point takes $O_{t,\eps}(N^\eps)$ time.
\end{theorem}

Section~\ref{sec:dpf} gives the exact condition on a family of
coalitions for such keys to exist. Both theorems use a fixed protocol
for each choice of the parameters, including $\eps$. We count the
construction of the polynomials and charge bit operations for
extension-field arithmetic on a word RAM with $O_{p,\eps}(\log N)$-bit
words, with the analogous convention for $t$. The protocols use no
advice or database preprocessing. For two servers,
Appendix~\ref{sec:two} gives a single protocol with $N^{o(1)}$ time
per unit answer. All our constructions use Ragavan's row theorem
(Theorem~\ref{thm:row}). The converse in Theorem~\ref{thm:general}
is independent of it.

\subsection{How to separate a product}

The client will extend the initial words to queries $q_i$ using fresh
random bits. For each public position $y$, we seek an identity
\begin{equation}\label{eq:goal}
 [y=\alpha]=\sum_{i=1}^p\sum_m c_{i,m}\,A_{i,m,y}(q_i).
\end{equation}
The local polynomials $A_{i,m,y}$ may depend on $y$. The queries,
indices $m$ and coefficients $c_{i,m}$ are common to all records. Server $i$ can then send $\sum_y f_y A_{i,m,y}(q_i)$ for
each $m$, and the client takes the indicated linear combination.

Consider a product $G_1G_2G_3$ with one monomial in each word. The
first step uses only servers 1 and 2. It puts the product in the form
\[
       \left(P_2(q_2)+\sum_S u_2^S B_{1,S}(q_1)\right)G_3,
\]
where $u_2^S$ is a short product of bits known to the client. Now
$G_3$ needs to meet just one other server's monomial at a time. We
separate $P_2G_3$ on the pair $(2,3)$ and each $B_{1,S}G_3$ on the
pair $(1,3)$, carrying the client coefficient $u_2^S$ along unchanged.
Repeating this step adds one server at a time.

Two costs govern this procedure. First, both $P_2$ and $B_{1,S}$ must
have small degree, since either can enter the next product.
Sections~\ref{sec:row} and~\ref{sec:separate} bound both degrees and
show how to use the same random masks for every term at every position.
Second, there can be too many terms to list quickly. The direct
expansion in Section~\ref{sec:basic} already gives the communication
bound, but can take polynomial time in $N$ per record.
Section~\ref{sec:fast} uses this protocol on short addresses. It keeps
each block answer as a single bit until only a small fraction of the
answers still need to be expanded.

\subsection{Relation to previous work}

For $p$ servers and privacy against $p-1$ of them, Alman, Huang and
Yeo~\cite{AHY} obtain communication
$2^{O_p(\sqrt{\log N\log\log N})}$. Adapting the server tree of
Barkol, Ishai and Weinreb~\cite{BIW}, Ragavan~\cite[Theorem~8.8]{R}
obtains $2^{O_p(J^{1+r})}$, where $r=\ceil{\log p}$. In particular,
three servers with privacy against two cost $2^{O(J^3)}$ bits in
this construction. Theorem~\ref{thm:pir} reduces the exponent of $J$
to two for all fixed $p$, answering the question in
Section~12 of~\cite{R}.

The communication and running time bounds hold simultaneously.
Ragavan~\cite[Theorem~5.1]{R} proves the two-server communication
bound without a bound on server time. Ball, Podolskii and
Prior~\cite[Theorem~22]{BPP} achieve it with polynomial server time.
Wang~\cite{W} treats arithmetic PIR over arbitrary finite fields.
For $p$ servers, Ragavan's protocol with $O_{p,\eps}(N^{1+\eps})$
server time and no preprocessing~\cite[Theorem~9.16 and
Corollary~9.37]{R} communicates $2^{O_{p,\eps}(J^{2r+1})}$ bits.
We achieve the same server time with $2^{O_{p,\eps}(J^2)}$ bits.

The two-server calculation uses Ragavan's row polynomials and
homogenization identity~\cite[Theorem~5.3 and Lemma~5.6]{R} with the
masked products of Ball, Podolskii and Prior~\cite[Appendix~A.2]{BPP}.
Bhattacharyya~\cite[Lemmas~4--6]{Bha} combines these ideas over $\F$
and proves a sharper bound on the row's entry degree. We use Ragavan's
parameters and keep track of the degree of the polynomial computed
from the masked products, since it will enter later separations.

Boyle, Gilboa, Ishai and Kolobov~\cite{BGIK} give statistically private
three-party DPFs with subpolynomial keys. With privacy against one party,
Ragavan~\cite[Corollary~10.8]{R} and Ball, Podolskii and
Prior~\cite[Theorem~30]{BPP} give perfect binary DPFs with
$2^{O(J^3)}$-bit keys. For a suitable prime field as the output
group, Ball et al.~\cite[Theorem~27]{BPP} obtain $2^{O(J^2)}$ bits.
For binary outputs and one corruption this last key bound follows
from Bhattacharyya's code~\cite[Lemma~2 and Proposition~3]{Bha}.
Give each party one of the three uniform block locations and evaluate
the encoding of $e_y$ at that location. An extra message coordinate
serves as a dummy target for payload zero. Theorem~\ref{thm:dpf}
extends the bound to all fixed honest-majority thresholds and bounds
the cost per point.

The use of overlapping pairs in three-party DPFs~\cite{BKKO,ZYP}
motivated our choice of holder sets. For example, the branch assignment
in~\cite[Figure~3]{ZYP} lets parties reuse keys from two instances.
Here we replicate a PIR query among its holders and give each of them
a fresh share of its decoding vector.

\section{Separating one product}\label{sec:row}

Call the server that holds the current monomial the \emph{old} server
and the one we are adding the \emph{incoming} server. Write $g_i$ for
the old bits and $u_a$ for the incoming bits. The client samples an
independent uniform bit $b_{ai}$ for each pair of coordinates. It
gives the old server $b$ and the incoming server the array
\begin{equation}\label{eq:mask}
                  v_{ai}=b_{ai}+(1+u_a)g_i .
\end{equation}
Ball et al.~\cite[Appendix~A.2]{BPP} use this masked product. The two arrays
will be reused across all monomials in a single step. The underlying
bits $g$ and $u$ can have any joint distribution.

For instance, suppose the old server has just one bit $g$. Write $b_a$
and $v_a$ for its pads and masks. Direct substitution gives
\[
 u_1u_2g=
 \underbrace{(u_1+u_2)v_1+(1+u_2)v_2}_{\text{incoming answer}}
 +\underbrace{(g+b_2)+u_1 b_1+u_2(b_1+b_2)}_{\text{old answers with client coefficients}}.
\]
The old server supplies $g+b_2,b_1,b_1+b_2$ and the client multiplies
them by $1,u_1,u_2$, respectively. The initial product has degree two
in $u$. Each coefficient the client must keep has degree at most one.
The lemma below makes a larger drop possible for long products.

\pa{Row polynomials}
We write $\wt(a)$ for the number of ones in the binary expansion of $a$.
For a multi-index $\nu$ put $|\nu|=\sum_i\nu_i$. The quantity $\wt(|\nu|)$
counts ones after carrying, whereas $\sum_i\wt(\nu_i)$ counts ones
before carrying. For example, $\nu=(1,1)$ gives one and two, respectively.
We use the following theorem in an ordinary polynomial ring. Later,
for polynomials in bits, we reduce each variable modulo $X^2=X$.

\begin{theorem}[Ragavan~{\cite[Definition~5.2 and Theorem~5.3]{R}}]\label{thm:row}
For $d,h\ge1$ there is $R(Z)=\sum_\alpha c_\alpha Z^\alpha$ in
$\F[Z_1,\ldots,Z_d]$ of degree at most $2^{24h}d^3$ with
$\sum_i\wt(\alpha_i)\le d+8h$ on its support. For each $g\in\F^d$ write
\[
 R(g+Z)=\sum_\nu\kappa_\nu(g)Z^\nu .
\]
Then $\kappa_0(g)=\prod_i g_i$ and $\kappa_\nu(g)=0$ whenever
$0<\wt(|\nu|)<h$. We call $h$ the gap.
\end{theorem}

A pass splits a monomial into a polynomial $P$ the incoming server
can compute and a residual $D$ of smaller degree in $u$.

\begin{lemma}[One pass]\label{lem:pass}
Let $\mu=u^S\prod_{i\in I}g_i$, where $u^S=\prod_{a\in S}u_a$,
$s=|S|$, and $d=|I|\ge1$. If $h\ge1$ and $24h+3\log d<s$, then there
are Boolean polynomials $P$ and $D$ with
\[
 \mu=P(u,v)+D(u,g,b),\qquad
 \deg P\le s+d+8h,\quad \deg_u D\le s-h,\quad \deg_{g,b}D\le d+8h
\]
on every assignment satisfying~\eqref{eq:mask}. Only the selected
coordinates and their corresponding masks are needed.
\end{lemma}

\begin{proof}
Relabel $I$ as $1,\ldots,d$. In $E=\mathbb F_{2^s}$ fix a binary basis
$(e_a)_{a\in S}$ and a binary linear map $\pi:E\to\F$ with $\pi(1)=1$.
Set $Q=2^s-1$ and
\[
 \zeta=\sum_{a\in S}e_a(1+u_a),\qquad \rho_i=\sum_{a\in S}e_a b_{ai},
 \qquad V_i=\sum_{a\in S}e_a v_{ai}=\rho_i+\zeta g_i.
\]
The hypothesis gives $\deg R\le 2^{24h}d^3<2^s$ for the row of
Theorem~\ref{thm:row}. Thus the homogenization
\begin{equation}\label{eq:hom}
 P=\pi\left(\sum_\alpha c_\alpha\zeta^{Q-|\alpha|}V^\alpha\right)
  =\pi\left(\sum_\nu\kappa_\nu(g)\zeta^{Q-|\nu|}\rho^\nu\right)
\end{equation}
has nonnegative exponents. Every term of the expansion of $V^\alpha$
has $|\nu|\le|\alpha|\le Q$. Expanding $V_i=\rho_i+\zeta g_i$ gives
the second equality even at $\zeta=0$. We use the polynomial convention
$X^0=1$ throughout. The constant term in $\rho$ is
$(1+u^S)\prod_i g_i$ because $\zeta=0$ exactly when all selected $u_a$
are one. After substituting~\eqref{eq:mask}, define
\[
 D=\mu+P=\prod_i g_i+
 \pi\left(\sum_{\nu\ne0}\kappa_\nu(g)\zeta^{Q-|\nu|}\rho^\nu\right).
\]
Subtracting from $Q$ complements the $s$ binary digits, so for each
nonzero summand inside the projection we have
$\wt(Q-|\nu|)=s-\wt(|\nu|)\le s-h$.
Every Frobenius power of an affine form in bits is affine, so this
bounds the $u$-degree. For the other two bounds use the first expression
in~\eqref{eq:hom}. Each set bit of an $\alpha_i$ contributes a linear
form in $v$ or, after substitution, a form of degree at most one in
$(g,b)$ with coefficients depending on $u$. The factor involving $\zeta$
contributes at most $s$ to total degree and zero to $(g,b)$-degree.
Both bounds on $D$ hold for the same multilinear polynomial.
Indeed, for each fixed $g,b$ the coefficients of $u$-monomials of
degree above $s-h$ vanish. As multilinear polynomials in $g,b$
these coefficients are therefore zero. Every term of $D$ contains
an old variable, since setting $g=b=0$ gives zero.
\end{proof}

To recover the two-bit example, take $R(Z)=Z$ and use the basis
$1,\theta$ of $\mathbb F_4$ with $\theta^2=\theta+1$. The constant
coordinate of $\zeta^2 V_1$ is $(u_1+u_2)v_1+(1+u_2)v_2$. Here the
row has degree one, so $\deg R\le Q$ holds directly.

\begin{lemma}[Cost of a pass]\label{lem:rowcost}
Suppose $s,d,h=O_p(L)$, $L\le w$, and Lemma~\ref{lem:pass} applies.
Finding the row and listing both output polynomials takes time
$2^{O_p(LJ)}$ for coordinate names of length polynomial in $w$.
The constant in the exponent depends only on the degree bounds,
up to polynomial overhead for the names.
\end{lemma}

\begin{proof}
Each individual exponent is at most $Q$, so a multi-index uses $ds$
binary positions. Enumerate sets of at
most $d+8h$ positions and reject ordinary degrees above $2^{24h}d^3$.
This gives at most $(1+ds)^{d+8h}=2^{O_p(LJ)}$ unknown binary coefficients.
For every Boolean center impose the required constant term and the
forbidden zero coefficients. In characteristic two every exponent of a
translated term is a coordinatewise binary submask of its input exponent,
by expanding the Frobenius factors. Thus the same enumeration suffices
for the equations, with a further $2^d$ choices of center. For a submask $\nu$ of $\alpha$ the entry is $g^{\alpha-\nu}$.
All other entries are zero. Binary elimination
with a fixed column order and zero free variables succeeds by
Theorem~\ref{thm:row}.

Use the first monic irreducible of degree $s$ in a fixed order, a
polynomial basis and projection to the constant coordinate. Trial
division costs $2^{O(s)}$. In the first expression in~\eqref{eq:hom},
both before and after substitution, there are $O_p(L)$ Frobenius
factors per monomial, each with $O(s+1)$ summands. Expand, reduce
Boolean powers, project and sort to cancel equal terms locally.
Add $\mu$ after substitution to form $D$ and cancel again. The
$u$-degree bound holds for this sum, so we finish the cancellation
before passing on any residual term.
\end{proof}

\section{Adding servers}\label{sec:separate}

We want to extend $p$ initial strings $r_1,\ldots,r_p$ to queries
$q_1,\ldots,q_p$ once, so that we can separate many different products
using these queries. First we describe the algebra of one insertion.
Then we prove privacy for the shared arrays and bound the degrees
through all insertions.

\subsection{Which server evaluates a term?}

Each server starts with a sequence of lists of bits, or \emph{labels},
computed from its own string $r_i$. The client includes the string
and the lists in the query. All list lengths are fixed before it draws
its coins. A typical label is a product of bits in
a block of $r_i$. Splitting the block in half writes the label as a
product of two labels in the next list. We call this a \emph{refinement}.
In Section~\ref{sec:fast} we also use a sum of such products. All list positions and all
refinement formulas are public. The formulas need only hold on lists
computed from actual strings.

Start with a product $\prod_{\ell=1}^p G_\ell(r_\ell)$, where $G_\ell$
is a monomial in the first list of server $\ell$. After processing
servers $1,\ldots,j$, every term has the form
\begin{equation}\label{eq:term}
 c\,G(q_i)\prod_{\ell>j}G_\ell(r_\ell),\qquad i\le j .
\end{equation}
We call $i$ the owner of the term because its query suffices to
evaluate $G$. The client knows the coefficient $c$. Initially
$i=j=1$, $G=G_1$ and $c=1$. We allow empty products.

To insert server $j+1$, leave $c$ and the factors beyond $j+1$ alone.
Apply Lemma~\ref{lem:pass} repeatedly to the pair $(i,j+1)$. Each pass
produces a polynomial for the incoming server and a residual. We keep
the former and apply the next pass only to monomials of the residual.
Between groups of passes we refine the incoming labels. For a cutoff $H$ specified below, we arrange
that every surviving monomial uses fewer than $H$ bits of the last
incoming list, denoted by $u_{j+1}^{\rm last}$. Grouping these terms gives
\begin{equation}\label{eq:separation}
 G(q_i)G_{j+1}(r_{j+1})=
 P(q_{j+1})+\sum_{|S|<H}(u_{j+1}^{\rm last})^S B_S(q_i).
\end{equation}
Here and below a query on the right includes all bits appended during
the insertion. Expanding $P$ and the $B_S$ restores~\eqref{eq:term}
at $j+1$. The monomials of $P$ now belong to $j+1$. Those of $B_S$
stay with $i$, and the client multiplies $c$ by $(u_{j+1}^{\rm last})^S$.

Record $S$ on the old server's branch and $\varnothing$ on the
incoming server's branch. A final index
$m=(S_2,\ldots,S_p)$ specifies the coefficient
\begin{equation}\label{eq:coeff}
                c_m=\prod_{j=2}^p (u_j^{\rm last})^{S_j}.
\end{equation}
We use the same indices for every server and every $y$. For each
$i,m,y$, define $A_{i,m,y}$ to be the sum of the monomials with
owner $i$ and index $m$ in the expansion at $y$, or zero if there
are none. Since every step distributes over sums, this gives
\eqref{eq:goal} for any initial expansion of equality into such products.

\subsection{One query for all records}

At each pass on $(i,j+1)$, take $g$ to be \emph{all} current query
coordinates of server $i$, including every pad from earlier passes.
Take $u$ to be the entire current list of server $j+1$. Append $b$
only to $q_i$ and $v$ only to $q_{j+1}$ as in~\eqref{eq:mask}.
Each pair and pass gets a uniform pad array of public dimensions,
independent of the initial strings and all other arrays. Use one
array for all monomials, slots and records of that pass, even when
there are no terms to process.

During its insertion, server $j+1$ uses as $u$ only lists computed
from $r_{j+1}$. In particular, a mask it receives from one old server
never enters its list for another old server. At the next insertion
$j+1$ is itself an old server, and all its masks become available as
coordinates of $g$.

\begin{lemma}[Visible queries]\label{lem:privacy}
For every set $T$ of servers there is a deterministic map $\Phi_T$
such that $(q_i)_{i\in T}=\Phi_T((r_i)_{i\in T},\xi_T)$.
The string $\xi_T$ is uniform and independent of all initial strings.
Its bits appear verbatim in the visible queries at positions
determined by $T$ and the public schedule.
\end{lemma}
\begin{proof}
Take $\xi_T$ to consist of the pads on pairs whose old endpoint
is visible and the masks on pairs whose only visible endpoint is
the incoming server. The map $\Phi_T$ processes the passes in order.
When both endpoints are visible, it reads the pads from $\xi_T$ and
computes the masks. When only the old server is visible, it copies
the pads from $\xi_T$. When only the incoming server is visible, it
copies the masks from $\xi_T$. It skips pairs with neither endpoint
in $T$.

To justify the third case, condition on the full history up to the pass,
including the hidden query, and on the fresh pads for the other pairs.
Now $g$ and $u$ are fixed. Equation~\eqref{eq:mask} translates a fresh
uniform array by a fixed array, so the visible segment is uniform even
under this conditioning. At the next pass $g$ can include the hidden
pads from the present pass. Conditioning anew gives the same conclusion.
All computations at visible endpoints use only their visible history
and initial strings. Induction gives the claimed joint law.
\end{proof}

In particular, if any $p-1$ initial strings jointly hide the target,
so do the corresponding queries. The stronger statement about the
random bits will be useful for smooth codes.

\subsection{Degrees through an insertion}\label{sec:schedule}

The next lemma bounds the degrees on \emph{both} sides of
\eqref{eq:separation}. In both applications $L$ counts blocks of an
address and $C$ counts refinements. Put
\[
                 H=\ceil{12\log(1+256pw)}\ge96.
\]

\begin{lemma}[Degree bound]\label{lem:degree}
Suppose each initial monomial $G_i$ uses at most $2L$ labels, where
$2H(C+1)\le L\le w$. Each of $C$ refinements writes a label as a sum
of products of at most two next-list labels. Then
\eqref{eq:separation} holds at every insertion using $192$ passes
per list and $192J$ additional passes on the last list. Every local
monomial has degree at most $48pL$ in the transmitted coordinates.
The same bounds hold if we make more passes on the first list.
\end{lemma}
\begin{proof}
Within a list, send a term with no old factor to $P$ and keep terms
of incoming degree $s<H$ for the next refinement. For all other
terms use Lemma~\ref{lem:pass} with $h=\floor{s/48}$, adding the
incoming part to $P$ and continuing with the residual. Perform all
cancellations within each call before processing its residual.
Terms from different calls can be kept separate.

Follow a single term through these operations, choosing one child at
each expansion. Let $s_c$ denote its incoming degree on entry to list
$c$, with $s_c=0$ if the branch has already ended. While $s\ge H$ we have $h\ge s/96$.
After $192$ passes the degree is either below $H$ or at most $s_c/4$,
since $(95/96)^{192}<1/4$. Each refinement at most doubles the degree
on a branch. Hence
\begin{equation}\label{eq:schedule}
 s_0\le2L,\qquad s_{c+1}\le\max(2H,s_c/2),\qquad
 \sum_{c=0}^C s_c\le4L+2H(C+1)\le5L .
\end{equation}
The additional passes at the end leave degree below $H$, since
$2w(95/96)^{192J}<1$. This gives the client factors
in~\eqref{eq:separation}.

On list $c$ the sum of all gaps $h$ on the branch is at most $s_c$.
At a call with degrees $s,d$, the residual has old degree at most
$d+8h$ and the part sent to $P$ has total degree at most $d+8h+s$.
A branch pays this extra $s\le s_c$ at most once, since it ends
as soon as it enters $P$. Starting with old degree $d_0$, either
output therefore has degree at most
\[
                      d_0+9\sum_c s_c\le d_0+45L .
\]
Starting from $2L$ and adding at most $45L$ per insertion gives the
claimed $48pL$ bound. During a refinement the incoming degree is at
most $2L$ by~\eqref{eq:schedule}, so the same bound covers intermediate
monomials.

These estimates apply up to the first call at which the numerical
hypothesis of Lemma~\ref{lem:pass} might fail. At that call the old
degree would satisfy $1\le d\le48pL\le256pw$, giving
$24h+3\log d\le s/2+H/4\le3s/4<s$. Thus every call is valid.
\end{proof}

\subsection{Query size and local work}

If a list has $U$ bits and an old query has $q$ bits, one pass adds
$qU$ bits to each endpoint. Thus the old length grows by a factor
$1+U$ and the incoming query gains the same increment. For fixed $p$
the query lengths stay within $2^{O(J^2)}$ if the initial lengths
obey that bound and, for each insertion,
\begin{equation}\label{eq:dict}
 \sum_{\text{passes}}\log(1+U)=O(J^2),\qquad
 \log(1+U_{\rm last})=O(J).
\end{equation}
Over $p-1$ insertions the logarithmic costs add. The second
inequality bounds the number of possible indices by
$\prod_{j=2}^p(1+U_{j,\rm last})^H=2^{O(J^2)}$.
Once the lists are available, the client fills in the arrays and
computes~\eqref{eq:coeff} in $2^{O(J^2)}$ time. Only the servers
enumerate the monomials of the separation.

The servers traverse the expansion in a common order of variables,
subsets and field coordinates. A server needs the values of the
coordinates only when it evaluates a monomial it owns. If $C=O(J)$ and every refinement is
a single product, a path has $O_p(J)$ passes under the stated schedule.
Lemma~\ref{lem:rowcost} bounds both the work and the number of children
per pass by $2^{O_p(LJ)}$. Multiplying these bounds along the path
gives a cost per initial term of
\begin{equation}\label{eq:work}
                               2^{O_p(LJ^2)}.
\end{equation}
This counts the traversal of all branches. In Section~\ref{sec:fast}
we charge separately for the initial extra passes and the branching
at one refinement into a sum.

\section{A low-degree PIR on XOR shares}\label{sec:basic}

We first separate a direct expansion of equality. To keep the degree
small, the client sends products of bits within each block as individual
query coordinates.

\begin{proposition}[Basic protocol]\label{prop:basic}
For fixed $p\ge2$, there is a perfectly $(p-1)$-private binary linear
PIR on $2^w$ records with communication and client time $2^{O_p(J^2)}$.
For fixed $y$, the unit-answer bits are polynomials of degree
$O_p(w/J^2)$ in the transmitted query bits. They can all be listed in
$2^{O_p(w)}$ time.
\end{proposition}

\begin{proof}
Give the $p$ servers uniformly random $w$-bit words $x_i$ conditioned
on $\sum_i x_i=\alpha$. For each address $y$,
\begin{equation}\label{eq:raw}
 [y=\alpha]=\prod_{a=1}^w
       \left(1+y_a+\sum_{i=1}^p x_{i,a}\right).
\end{equation}
Expand into at most $(p+1)^w$ terms, taking $1+y_a$ as a single public
bit. A term uses a subset of the coordinates of each $x_i$.

Let $B$ be the least power of two at least $J^2$ and $L=\ceil{w/B}$.
Use $C=\log B$ refinements.
Pad each word by zeroes to $LB$ bits. At level $c$ partition it into
$L2^c$ pieces of width $B_c=B/2^c$. For each piece include the product
of the bits in every subset of that piece, including the empty set.
Each server's initial string is its word. The client sends the word
and all these lists as query coordinates. At level zero each term of
\eqref{eq:raw} uses at most $L$ labels per server. Bisecting each
piece gives exactly the required refinement, and the last list has
size $2LB$. Thus
\[
 U_c=L2^c 2^{B_c},\qquad
 \sum_{c=0}^{\log B}\log(1+U_c)=O(B+J\log B).
\]
With the extra passes at the last level this verifies~\eqref{eq:dict}.
The starting words of any $p-1$ servers are uniform, so
Lemma~\ref{lem:privacy} proves privacy.

For each $y$ separate every term by~\eqref{eq:separation}.
With the client coefficients~\eqref{eq:coeff}, this proves
\eqref{eq:goal} for every choice of coins. A server returns the
vector whose $m$th bit is $\sum_y f_y A_{i,m,y}(q_i)$.
Lemma~\ref{lem:degree} gives degree at most $48pL$ in the transmitted
coordinates. We count a transmitted product as one variable even
when its constituent bits also appear in the query. The enumeration cost is
$(p+1)^w 2^{O_p(LJ^2)}=2^{O_p(w)}$, including grouping by owner and
index. For the finite exceptional word lengths with $L<2H(C+1)$
the client sends just the XOR shares and the first server returns
the entire database. Its answers have query degree zero, and the
decoding vector on this answer is $e_\alpha$.
\end{proof}

\pa{Why the degree matters}
If $p$ servers send at most $a$ answer bits each, on queries of at
most $q$ bits, and the database-linear answers have query degree at
most $D$, exact linear decoding gives
\[
                     N\le pa\sum_{r=0}^D\binom qr .
\]
To see this, fix one execution for each target. The coefficient
vectors of the query monomials in the answer bits must span every
$e_\alpha$. If $\log(q+a)=O_p(J^2)$, then $\log(pa)=o(w)$ and
$\sum_{r=0}^D\binom qr\le(1+q)^D$, so $D=\Omega_p(w/J^2)$.
Proposition~\ref{prop:basic} attains this order. The next construction
uses the degree bound to control how many products the client must list.

\section{Faster evaluation by delaying expansion}\label{sec:fast}

The direct expansion has up to $(p+1)^w$ terms for one position $y$.
We reduce this cost in two steps. First, a PIR protocol inside each
address block replaces the product over bits by a short sum of block
answers times decoding coefficients. We could expand each answer
immediately, but that would again cost as much as $2^{O_p(w)}$.
Instead, we first run several separation passes treating each block
answer as a single query bit. Only the surviving incoming factors
will need their polynomial expansions.

\subsection{Block queries and a short product expansion}

We give a protocol for each integer $K\ge1$ and each dyadic rational
$0<\eta<1$. We choose them as a function of $p$ and $\eps$ at the
end of the proof. Put
\[
 B=KJ^2,\quad L=\ceil{w/B},\quad W=LB,\qquad
 j_B=\ceil{\log(B+2)} .
\]
Pad addresses with zeros to $W$ bits and write them in $L$ blocks of
$B$ bits. For each block
$b$ of $\alpha$, independently run the query algorithm of
Proposition~\ref{prop:basic} with $p$ servers on $2^B$ positions.
Write $r_{b,i}$ for its query to server $i$, $a$ for a common padded
number of answer bits per server, and $c_{b,i,m}$ for its decoding
coefficients. For $z\in\F^B$ write
$A_{i,m,z}(r_{b,i})$ for its unit-answer bit. The public polynomials
are the same across blocks. The basic protocol gives
\begin{equation}\label{eq:inner}
 \log(2+a+|r_{b,i}|)=O_p(j_B^2),\qquad
 \deg A_{i,m,z}\le D=O_p(B/j_B^2).
\end{equation}
Specifically, take $D=48p\ceil{B/B'}$, where $B'$ is the least
power of two at least $j_B^2$. This also covers the exceptional lengths
where the basic protocol returns the whole block database. In that
case $a=2^B$ and the degree is zero. The exceptional block widths
are bounded in terms of $p$ alone, so the constants in~\eqref{eq:inner}
are independent of $K$. For fixed $K$ only finitely many $w$ give
such a width.

For each $b,i,m$ independently, sample $p$ bits $\gamma_{b,i,m,k}$
uniformly subject to $\sum_{k=1}^p \gamma_{b,i,m,k}=c_{b,i,m}$. The initial
string of server $k$ consists of its $r_{b,k}$ and all its $\gamma_{b,i,m,k}$.
Fix any $p-1$ servers. Their inner queries jointly hide the target
by block privacy and independence across blocks. Even conditional on
all inner queries, coefficients and targets, the $\gamma$ bits they see
are independent and uniform. Thus their full initial strings hide the
target.

For a public address $y=(y_1,\ldots,y_L)$ we have the identity
\begin{equation}\label{eq:outer}
 [y=\alpha]
 =\prod_{b=1}^L\left(
     \sum_{i=1}^p\sum_{m=1}^a\sum_{k=1}^p
           A_{i,m,y_b}(r_{b,i})\, \gamma_{b,i,m,k}\right).
\end{equation}
Each parenthesis equals $[y_b=\alpha_b]$ by inner correctness.
Expansion across blocks uses at most
$(p^2 a)^L=2^{O_p(Lj_B^2)}$ terms. Each server contributes at most
two factors per block. We initially treat an entire $A$ as one label.
The client supplies these bits for \emph{every} $z\in\F^B$ along
with the server's own shares. Thus the first list is independent of the
record $y$ at which a server will evaluate its answer.

\subsection{Delayed expansion}

Apply the separation procedure to~\eqref{eq:outer}. On each insertion
first perform a fixed number $R_\eta\ge192$ of passes on the initial
list, chosen so that $2(95/96)^{R_\eta}\le\eta$. The incoming degree
of a residual term is then at most $\eta L+H$.
At this point expand \emph{only the incoming labels in that residual}.
The old server's labels and those in the polynomial $P$ already
assigned to the incoming server remain individual query bits. Both
endpoints have kept their first lists.

Let $M$ be the least power of two at least $\max(2,D)$. There
will be $C=\log M$ refinements. If $L<2H(C+1)$, skip both the
inner and outer protocols. Use empty queries and have the first
server return the database, with decoding vector $e_\alpha$.
This rule covers finitely many lengths for fixed $p,K$, since
$H(C+1)=o(L)$. At every other length use the following lists.

For each server and each block let the primitive bits
be its inner query and its coefficient shares for that block. In addition
to the initial list, supply lists for $r=M/2,M/4,\ldots,1$. The list
for $r$ contains, separately for each block, all products of at most $r$
primitive bits. Include the empty product. Order primitive indices
canonically.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Expand each surviving $A$ label into its polynomial from
Proposition~\ref{prop:basic}. For each monomial split its at most $M$
indices into two lists of at most $M/2$ each. Thus each summand is a
product of at most two new labels. A $\gamma$ label is already primitive.
\item In the remaining levels, halve the index lists in the same way.
Each label now refines into one product. Use the ordinary schedule of
Section~\ref{sec:schedule} at these levels, including the final passes.
\end{itemize}
Each term of the first refinement has at most two factors per
surviving label. Thus Lemma~\ref{lem:degree} applies even though this
one refinement can produce many terms.

\subsection{The cost of a unit answer}

\begin{proof}[Proof of Theorem~\ref{thm:pir}]
Consider lengths with $L\ge2H(C+1)$. The initial strings are
private against any $p-1$ servers. Refinements
are local, so Lemma~\ref{lem:privacy} gives privacy for the full queries.
Apply Lemma~\ref{lem:degree} to each product in~\eqref{eq:outer}.
Equation~\eqref{eq:separation} preserves its value at each insertion.
This gives~\eqref{eq:goal}, hence correctness and linearity.

\pa{Communication and client time}
The first list has $La(2^B+p)$ bits per server, so its log size
is $O_p(B+J)$.
The client computes all $2^B$ unit answers per block using
$2^{O_p(B)}$ work per position. The total fits the client bound since
$B=KJ^2$ and $\log L\le J$.

There are $2^{O_p(j_B^2)}$ primitive bits per block per server. Counting
products of at most $r$ such bits in a single block and summing over
blocks gives
\begin{equation}\label{eq:products}
 \log(1+U_r)=O_p(J+rj_B^2),\qquad
 \sum_{r=M/2,M/4,\ldots,1}\log(1+U_r)=O_p(J\log M+B).
\end{equation}
Here we used $M j_B^2=O_p(B)$, the degree estimate from the basic
protocol. For fixed $K$, $j_B^2=O_K((\log J)^2)=o(J)$. Thus the final
list has log size $O_p(J)$ for large enough $w$. Allowing $R_\eta$
passes on the first list, $192$ on each subsequent list and $192J$
more on the last gives~\eqref{eq:dict}. Generating the lists, extending
the queries and computing every coefficient in~\eqref{eq:coeff} takes
$2^{O_{p,K,\eta}(J^2)}$ time. This also bounds the communication.

\pa{Server time}
Let $\mathcal T$ be the work to compute the whole unit-answer vector for one
server at a fixed $y$. The initial sum has at most $(p^2a)^L$ terms.
At the first refinement of each insertion, at most $\eta L+H$ labels
remain on any one branch. Each has at most $2^{O_p(B)}$ monomials,
which can be listed in the same time. Every subsequent refinement has
one child. Finally, there are $O_p(J+\log M+R_\eta)$ passes on a path
through all insertions, with work and branching bounded by
$2^{O_p(LJ)}$ per pass. A server can evaluate each of its monomials
as it reaches a leaf and add the result to the corresponding slot.
Consequently
\begin{equation}\label{eq:time}
\begin{aligned}
 \log\mathcal T \ \le\ 
 &\underbrace{O_p(Lj_B^2)}_{\text{initial products}}
  +\underbrace{O_p\big(B(\eta L+H)\big)}_{\text{expanding block answers}}\\
 &+\underbrace{O_p\big(LJ(J+\log M+R_\eta)\big)}_{\text{separation passes}}
  +\underbrace{O_{p,K,\eta}(J^2)}_{\text{lists and output slots}} .
\end{aligned}
\end{equation}
The last term allows even a full scan of the lists per leaf. The
constants in the first three terms are independent of $K$ and $\eta$.
In the first two this follows from using a single basic protocol for
each $p$. For the third, Lemma~\ref{lem:degree} bounds every degree
in Lemma~\ref{lem:rowcost} by $48pL$, irrespective of the number of
initial passes.

For fixed $K,\eta$, we have $Lj_B^2=o(w)$, $BH=o(w)$ and
$\log M+R_\eta=o(J)$. Since $BL=w+O(B)$ and
$LJ^2\le w/K+J^2$, it follows that
\[
                 \log\mathcal T\le c_p(\eta+1/K)w+o_{p,K,\eta}(w).
\]
In particular, every pair with $c_p(\eta+1/K)<\eps/2$ gives
$\mathcal T=O_{p,\eps}(N^\eps)$ once the pair is fixed as a function of
$p,\eps$. For all sufficiently large $w$, the lower-order terms
are at most $\eps w/2$. The finitely many remaining lengths affect
only the constant. Summing the unit answers weighted by $f_y$ over all $N$
records gives the claimed server time.

For example, take $c_p\ge1$ and $0<\eps\le1$. Choose $K$ to be the
next power of two above $4c_p/\eps$, set $\eta=1/K$, and use the
least admissible $R_\eta$. Then $R_\eta=O_p(\log(2/\eps))$. For
large enough $w$ the first list contributes $O_p(R_\eta KJ^2)$
to the sum in~\eqref{eq:dict}. The other lists contribute
$O_p(KJ^2)$ by~\eqref{eq:products}, including the last $192J$
passes. Thus the communication exponent is at most
$O_p(\eps^{-1}\log(2/\eps))J^2$ for sufficiently large $w$.
\end{proof}

\section{Perfectly private distributed point functions}\label{sec:dpf}

The PIR decoder in~\eqref{eq:goal} knows both the queries and the
coefficients. To distribute the computation, we have to decide who
receives each query and who can multiply its answer by the corresponding
coefficient. A five-party example illustrates the choice.

Index ten virtual servers by pairs of parties. Give the query for
$\{1,2\}$ to parties $3,4,5$ and share its decoding vector additively
among the same three parties. Do this for every pair. Parties $1,2$
together see nine queries, which the PIR protocol permits. They see
at most two shares of \emph{every} decoding vector. One missing query
protects the address, and one missing share per vector hides the
decoding coefficients even when the address affects those coefficients.

\subsection{Which coalitions can be tolerated?}

Let $V$ be a fixed nonempty finite set of parties and $\aaA$ a nonempty
downward-closed family of allowed corrupt sets. Write $\calM$ for the
maximal members of $\aaA$. The $Q^2$ condition~\cite{HM} is
\[
          S\cup T\ne V \quad\text{for all } S,T\in\aaA ,
\]
where $S=T$ is allowed. Equivalently, the complements of any two
maximal sets intersect.

An honest dealer on input $(\alpha,\beta)\in[N]\times\F$ distributes
one fixed-length key to each party. At a public point $y$, each party
locally evaluates its key to obtain a bit. We require the XOR over
all parties to equal $\beta[y=\alpha]$ for every choice of coins.
For every $T\in\aaA$, the joint distribution of its keys must be the
same for all $(\alpha,\beta)$.

\begin{theorem}[General corruptions]\label{thm:general}
If $\aaA$ satisfies $Q^2$, then for each fixed $\eps>0$ there are
perfectly private DPFs against $\aaA$ with key length and generation
time $2^{O_{\aaA,\eps}(J^2)}$ and point-evaluation time
$O_{\aaA,\eps}(N^\eps)$. If $Q^2$ fails, the parties can be partitioned
into two allowed sets, and in any such partition each side must hold
at least $N$ bits of keys in total. If $V$ itself is allowed, perfect
privacy is impossible.
\end{theorem}

\begin{proof}
\emph{Construction.}
Use the replicated sharing layout of~\cite{ISN}. For each $S\in\calM$
give one virtual server the holder set $\mathcal H_S=V\setminus S$. Run the
PIR of Theorem~\ref{thm:pir} with $p=|\calM|$ virtual servers.
If $p=1$, send $\alpha$ directly to its holders and use $[y=\alpha]$
as the unit answer with coefficient one. Every allowed set misses
all these holders.

Write $q_S$ for the query, $A_S(q_S;e_y)$ for the unit-answer vector
and $c_S$ for the decoding vector of server $S$. Give $q_S$ to every
member of $\mathcal H_S$. Independently for each $S$, sample vectors uniformly
subject to
\[
                     \sum_{i\in \mathcal H_S}\omega_{S,i}=\beta c_S
\]
and give $\omega_{S,i}$ to party $i$. At $y$ the party returns
\begin{equation}\label{eq:dpfeval}
               \sum_{S:\ i\in \mathcal H_S}
                  \langle \omega_{S,i},A_S(q_S;e_y)\rangle .
\end{equation}
Summing first over the holders of each query gives $\beta$ times the
PIR decoding on $e_y$. The numbers of virtual servers and copies of
each query depend only on the fixed family.

\emph{Privacy.}
It suffices to consider a maximal corrupt set $T$. It misses $q_T$,
and all remaining virtual queries together have a target-independent
distribution. For every $S$, the set $\mathcal H_S\setminus T$ is nonempty by
$Q^2$. The coalition therefore sees a proper subset of each additive
sharing. Conditional even on all queries, coefficients and inputs,
the visible shares are jointly uniform and independent. This proves
privacy of the full key tuple for both values of $\beta$.

\emph{Converse.}
If $S\cup T=V$, the sets $S$ and $T\setminus S$ form an allowed
partition by downward closure. Take any allowed partition and let
$X,Y\in\F^N$ be the XORs of the full evaluation vectors on its two
sides. Privacy makes each marginal law independent of the input. For
$\beta=0$, correctness gives $X=Y$, so the laws coincide. For $\beta=1$
we have $X=Y+e_\alpha$. The common law is therefore invariant under
translation by every unit vector. These vectors generate $\F^N$, so
the law is uniform. Since the keys on each side determine its vector,
each side holds at least $N$ bits of entropy. An empty side always
produces the zero vector, a contradiction when $V$ is allowed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dpf}]
Any two sets of size at most $t$ among $2t+1$ parties miss at least
one party. Theorem~\ref{thm:general} uses $\binom{2t+1}{t}$ virtual
servers and gives each physical party $\binom{2t}{t}$ queries. Both
are constants for fixed $t$. For at most $2t$ parties two allowed
sets cover all parties, ruling out sublinear keys for fixed $t$.
\end{proof}

For $t=1$ the holder sets are the three edges of a triangle. This
recovers the cyclic masking in Ragavan~\cite[Lemma~10.2]{R}, following
the decoder-sharing method of Boyle et al.~\cite[Section~3.2]{BGIK}.
For an $\ell$-bit payload reuse the queries and share the scaled
decoder vectors independently for each coordinate. The conditional
privacy argument still applies, and the length and time bounds grow
by at most a factor of $\ell$.

\subsection{Smooth codes with private groups of probes}

Tabulating a one-bit XOR protocol gives a linear code~\cite[Lemma~10.3]{R}.
Here the locations of several probes jointly hide the requested message
index. We spell out how a decoder finds the table entry for a key.

\begin{corollary}\label{cor:ldc}
For every fixed $t\ge1$ there is a binary linear code of dimension $N$
and length $n'$ with $\log n'=2^{O_t(J^2)}$ and an exact nonadaptive
$(2t+1)$-query XOR decoder. Each probe is uniform on the codeword, and
the joint law of any $t$ probe locations is independent of the requested
message index. At relative error rate $\delta$ the decoder succeeds
with probability at least $1-(2t+1)\delta$.
\end{corollary}

\begin{proof}
Fix $\eps=1$ and $\beta=1$ in Theorem~\ref{thm:dpf}. For each party
$i$ we give an injective parametrization of its key distribution by
$s_i=2^{O_t(J^2)}$ uniform bits. The inverse reads designated key
positions.

Indeed, a party sees a proper subset of the virtual queries. At the
base of the construction the visible XOR words are uniform. They
appear in the queries themselves. For the visible set $T$, use
$\Phi_T$ of Lemma~\ref{lem:privacy}. Its fresh bits $\xi_T$ also
appear in the visible queries. For the block protocol apply this argument within each
independent block, include the visible coefficient shares, which are
fresh uniform bits, and apply $\Phi_T$ again to the outer
queries. The whole-database alternative uses target-independent
queries, either the visible XOR words or an empty query. Finally, the
party's shares of the DPF decoder vectors are independent uniform bits
conditional on the queries. This accounts for all its randomness.
Every remaining key coordinate is a deterministic function of these
designated bits.

Let $s=\max_i s_i$. Pad each index to $s$ bits with independent
uniform bits. Write $k_i(z)$ for the key specified by the first $s_i$
bits of $z\in\F^s$. Encode $f$ by the linear map
\[
        C(f)_{i,z}=\sum_{y\in[N]} f_y\,\Eval_i(k_i(z),y),
        \qquad n'=(2t+1)2^s .
\]
To decode $f_\alpha$, generate the correlated keys for $(\alpha,1)$,
read off their indices, pad them, and probe these positions in a
uniform random order. Their XOR is $f_\alpha$ by DPF correctness,
so the encoding is injective. Random ordering makes every probe
uniform over all blocks and positions. Any $t$ locations hide
$\alpha$ by joint key privacy and local inversion. A union bound on
hitting a corrupted position gives the error guarantee.
\end{proof}

\section{Conclusion and Open Questions}

For every fixed $t$, a client can hide its index from any $t$ of $t+1$
servers with $2^{O_t((\log\log N)^2)}$ bits of communication, matching
the best known two-server bound. Sharing the decoder among $2t+1$
parties gives binary DPFs with the same bound on key length and
perfect privacy against any $t$ parties. We leave two questions open.

\pa{Point evaluation}
For each fixed $p\ge3$, can a single protocol achieve $N^{o(1)}$ time per
unit answer with $2^{O_p(J^2)}$ communication?
Appendix~\ref{sec:two} gives such a protocol for $p=2$.
For more servers, Section~\ref{sec:fast} gives $O_{p,\eps}(N^\eps)$
time per unit answer for every fixed $\eps>0$, but the constant in
the communication exponent depends on $\eps$.

\pa{Number of virtual servers}
Can we distribute the decoder among $2t+1$ parties using fewer than
$\binom{2t+1}{t}$ virtual servers while preserving the key bound and
perfect privacy? In Section~\ref{sec:dpf}, each query needs at least
$t+1$ holders so that every $t$-set misses a share of its decoding
vector. Each $t$-set must also miss an entire query. Only its complement
can hold that query, so distinct $t$-sets require distinct queries.

\clearpage
\appendix
\section{Two servers with near-linear evaluation time}\label{sec:two}

For two servers we can avoid the choice of $\eps$. We use the
odd-cycle lift, lowering and stage schedule of
Ragavan~\cite[Lemma~4.7, Proposition~5.7 and Theorem~5.11]{R}.
We give the argument from the row theorem. We start with $J^2$ positions. This shortens the recursion enough to
list its polynomial in subpolynomial time. The larger initial set makes
it important to count which query sets the recursion actually generates.

\begin{theorem}\label{thm:two}
There is a single family of perfectly correct and private binary linear
two-server PIR protocols with $2^{O(J^2)}$ communication and client time,
$N^{o(1)}$ unit-answer time, and $N^{1+o(1)}$ server time without
preprocessing.
\end{theorem}
\begin{proof}
We use a Boolean polynomial $F(\lambda,Y)$ on $m$ positions, with
one bit $\lambda_i$ per position and table variables $Y_u$ indexed by
sets of positions. The required identity is
\begin{equation}\label{eq:des}
 F(\lambda,Y+\Delta(\lambda))+F(\lambda,Y)=\prod_{a=1}^m\lambda_a,
 \qquad \Delta(\lambda)_u=\prod_{a\in u}\lambda_a .
\end{equation}
For a term $\lambda^a\prod_{u\in S}Y_u$, the set $a$ is its
\emph{answer set}, the members of $S$ are its \emph{query sets},
and $|S|$ is its table degree. The client will send a table of
$2^{|u|}$ bits for each distinct query set and receive $2^{|a|}$
bits for each distinct answer set.

\pa{Seed and lift}
Put $b=J^2$, $w_j=(b+1)2^j-1$ and let $k$ be least with $w_k\ge w$.
The starting polynomial is the single variable indexed by all $b$
positions. It satisfies~\eqref{eq:des} by definition. At stage
$j=1,\ldots,k$ write $m=w_{j-1}$ and number the new positions
cyclically modulo $2m+1=w_j$.
Let $F_i$ be the copy of the preceding design on the $m$ positions
following $i$, in cyclic order. Form
\[
                    \sum_{i\bmod (2m+1)} \lambda_i F_iF_{i+m}.
\]
Each $F_i$ changes under the shift by the product $a_i$ of the
$\lambda$ bits on its interval.
The two mixed terms containing a given $F_i$ cancel because
$\lambda_i a_{i+m}=\lambda_{i-m}a_{i-m}$. Each constant contribution
$\lambda_i a_i a_{i+m}$ is the full product and there are an odd number
of them. This proves~\eqref{eq:des} for the lift.

\pa{Lowering}
We maintain $|a|\le64(j+1)$ at the end of stage $j$.
Just after the lift, $|a|\le128j+1$. Reduce this upper bound in
steps of $j$, shortening the last step to end at $64(j+1)$. This
takes at most $64$ passes. In a pass with new bound $T$, leave
terms with $|a|\le T$ unchanged. For a term with $r=|a|>T$ take
$h=r-T$, so $1\le h\le j$. A term without table variables can be
discarded because its difference is zero. For a remaining term with
table factors $g_i=Y_{u_i}$ use Lemma~\ref{lem:pass} with the $r$
selected $\lambda_a$ as its incoming bits and substitute
\[
 b_{ai}=Y_{u_i}+Y_{u_i\cup\{a\}},\qquad
 v_{ai}=Y_{u_i\cup\{a\}}+\lambda_aY_{u_i}.
\]
These substitutions satisfy~\eqref{eq:mask}. Under the shift,
$v_{ai}$ changes by $\Delta_{u_i\cup\{a\}}+\lambda_a\Delta_{u_i}=0$.
Thus $P$ is invariant. The identity in Lemma~\ref{lem:pass} is
pointwise, so replacing the term by $D$ preserves its difference
even with these dependent pads. The answer
degree drops to at most $T$, the table degree increases by at most
$8h$, and each new query set adds at most one position to an old one.

Starting with $d_0=1$, the table degree is bounded by
$d_j=2d_{j-1}+512j<2^{j+11}$, since $\sum_{j\ge1}j/2^j=2$.
At every active call, $24h+3\log d<27j+33<64(j+1)\le T<r$,
so the row lemma applies throughout.

\pa{Communication}
To list possible query sets, take every cyclic copy of the preceding
list. For each pass keep the existing sets and add every set obtained
by adjoining one position to one of them. Remove duplicates. The
number of listed sets satisfies
\[
                  U_0=1,\qquad U_j\le w_j(1+w_j)^{64}U_{j-1}.
\]
The two child intervals are among the same $w_j$ copies. Therefore
$\log U_k=O(J^2)$, and each set has size at most $b+64k=O(J^2)$.
For answer sets take every subset of size at most $64(k+1)$.
Both sums of costs $\sum_u 2^{|u|}$ and $\sum_a2^{|a|}$ are
$2^{O(J^2)}$. Counting every subset of size $b+64k$ as a possible
query set would lose a factor of order $J$ in the exponent.

\pa{Uniform construction}
In one lowering at stage $j$ the number of exponent positions is
$O((j+1)2^j)$ and at most $O(2^j)$ are occupied. The sum of the
corresponding binomial coefficients is $2^{O(2^j\log(j+2))}$ by the
binomial bound, using all subsets if the weight cap exceeds half the
positions. The row computation of Lemma~\ref{lem:rowcost} has this
same bound, including all centers. Each of $O(2^j)$ Frobenius factors
has $O(j+1)$ choices. Identifying a set adds polynomial work in $w_k$.

Keep separate copies of terms produced by different calls, cancelling
only within a call. The sum of the number of terms and construction work
can then be bounded by $T_j$ satisfying
\[
 \log T_j\le 2\log T_{j-1}
           +O(\log(w_k+2)+2^j\log(j+2)).
\]
Indeed a lift takes the Cartesian product of two term lists at each
pivot, followed by at most 64 passes. Starting with polynomial work in
$w_k$, this gives
\[
 \log T_k=O\big(2^k(\log(w_k+2)+k\log(k+2))\big)
         =O\left(\frac{w\log(J+2)}{J}\right)=o(w).
\]
Here $2^k=O(w/J^2)$ for sufficiently large $w$. The client enumerates
only the lists of query and answer sets. Both can be generated within
the communication bound up to polynomial factors in $w_k$ by the
preceding recurrence and direct subset enumeration. Order each list
lexicographically by incidence vector. A server can locate any set
in this order by binary search in time polynomial in $w_k$ per lookup.

\pa{Queries and answers}
Embed the $N$ addresses as distinct $w_k$-bit words. Write $x|_u$ for the restriction of a word $x$ to $u$. For each
query set $u$, send an independent uniform bit table on $\F^{|u|}$
to the first server. Send the same table with the bit at $\alpha|_u$
flipped to the second. Each individual query is uniform. For record $y$ the server
substitutes its table entries at $y|_u$ for $Y_u$ and adds the product
of the table factors of each term, weighted by $f_y$, to slot
$(a,y|_a)$. The client adds both servers' slots $(a,\alpha|_a)$ over
all $a$. For $\lambda_i=[y_i=\alpha_i]$, selecting the slot for
$a$ contributes the factor $\lambda^a$ and the table entries on the
two servers differ by $\Delta(\lambda)_u$. Equation~\eqref{eq:des}
therefore gives $[y=\alpha]$ for each record. Only real records are visited. Constructing
the design and computing any one record's contribution takes $N^{o(1)}$
time, proving the theorem.
\end{proof}
\end{document}